\documentclass[11pt]{article}
\usepackage[margin=0.94in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newcommand{\Rea}{\operatorname{Re}}

\newcommand{\sigmin}{\sigma_{\min}}
\title{A Sharp Normalized Boundary Stability Margin for\\Ultra-Relativistic Ideal-Gas Shocks}
\author{Lin Tao\\Independent researcher, Shanghai, China}
\date{31 December 2026}
\begin{document}
\maketitle
\begin{abstract}
We quantify the loss of boundary conditioning for a strong planar shock of the special-relativistic Euler equations. For the gamma-law gas with $\gamma=4/3$ and fixed upstream density and pressure $n_0=1$, $p_0=1/100$, we specify Euclidean norms in dimensionless physical trace and flux coordinates. The minimum singular value $m(\Gamma_0)$ of the full linearized Rankine--Hugoniot map over the normalized closed frequency hemisphere satisfies
\[
 \lim_{\Gamma_0\to\infty}\Gamma_0^2 m(\Gamma_0)=\frac{3}{208\sqrt{111}},
\]
where $\Gamma_0$ is the upstream Lorentz factor. The proof retains the baryon, entropy, vorticity and acoustic modes. A nonvanishing left eigenrow describes the entire stable trace space, even at coalescence and glancing. An exact physical flux elimination identifies a positive glancing slack proportional to $\Gamma_0^{-2}$, and a half-plane factorization proves that no other frequency gives a smaller leading margin. The result concerns normalized linear boundary conditioning, rather than a new qualitative stability criterion or a nonlinear stability time scale.
\end{abstract}

\section{Physical model and normalized margin}
The uniform Kreiss--Lopatinski condition tests linearized shock boundary stability by a determinant or, equivalently at fixed state, invertibility of a boundary map. In special-relativistic hydrodynamics the acoustic emission threshold and qualitative stability criteria are known \cite{Kontorovich,FR}. A determinant alone does not determine how well-conditioned the physical boundary equations remain along a family of increasingly strong shocks: the choice of state coordinates, flux units and modal basis matters. We calculate the leading smallest singular value in a specified, physical normalization. In particular, we do not treat a determinant computed with singular eigenvector scales as a singular value.

Use light speed one, metric $\operatorname{diag}(-1,1,1,1)$, and the gamma-law equation of state $\gamma=4/3$. The conserved baryon current and stress--energy tensor are
\begin{equation}
 \partial_\mu N^\mu=0,\qquad \partial_\mu T^{\mu\nu}=0,\qquad
 N^\mu=nu^\mu,\quad T^{\mu\nu}=wu^\mu u^\nu+p g^{\mu\nu},
 \quad e=n+3p,\quad w=e+p=n+4p .
 \label{eq:model}
\end{equation}
Here $n$ is rest baryon density, $p$ pressure, $e$ energy density, $w$ enthalpy density, and $u$ future-directed unit four-velocity. A stationary shock in its rest frame lies at $x_1=0$. The upstream state occupies $x_1<0$ with $n_0=1,p_0=1/100$, hence $w_0=26/25$ and $h_0=w_0/n_0=26/25$. Its velocity is $(V,0,0)$ towards the shock, where $V=\sqrt{1-\varepsilon^2}$ and $\varepsilon=\Gamma_0^{-1}\downarrow0$. The downstream state has velocity $(v,0,0)$, Lorentz factor $G=(1-v^2)^{-1/2}$, and variables $n,p,w$ without subscript. We use the physical compressive Lax branch.

For the downstream perturbation trace define the dimensionless coordinates
\begin{equation}
 x=(R,P,U,W,Z)=\left(\frac{\delta n}{n},\frac{\delta p}{w},
 \delta u^{\hat1},\delta u^{\hat2},\delta u^{\hat3}\right),\qquad
 \delta u^\mu=(GvU,GU,W,Z),
 \label{eq:trace}
\end{equation}
where hatted components are spatial components in the orthonormal downstream fluid rest frame. In particular $U$ is not a coordinate velocity change in the shock frame. Normal modes have temporal and tangential frequencies $\tau\in\mathbb C$ and $\boldsymbol\eta\in\mathbb R^2$. Set $\Rea\tau\ge0$, $|\tau|^2+|\boldsymbol\eta|^2=1$. Tangential rotations are isometries of all the norms used here, so take $\boldsymbol\eta=(\eta,0)$ with $\eta\ge0$. Use the continuation of the space of decaying traces from $\Rea\tau>0$ on the imaginary boundary, as in the uniform Kreiss--Lopatinski test; these boundary-limit traces need not be literally exponentially decaying at a purely oscillatory frequency.

The input is the pair $(x,\psi)$ of an allowable downstream trace and normal graph displacement amplitude $\psi$ at the unit combined frequency, with norm $(\|x\|^2+|\psi|^2)^{1/2}$. There are no allowable upstream decaying traces, as proved below. The five output rows are the linearized baryon normal flux condition divided by downstream $n$, then the four \emph{shock-frame} stress--energy normal flux conditions divided by downstream $w$. The output norm is Euclidean. Denoting this exact normalized Rankine--Hugoniot map by $B_\varepsilon(\tau,\eta)$, set
\begin{equation}
 m(\Gamma_0)=\inf_{\Rea\tau\ge0,\ |\tau|^2+\eta^2=1,\ \eta\ge0}
 \sigmin B_\varepsilon(\tau,\eta),
 \label{eq:margin}
\end{equation}
where the stable trace space carries its inherited norm, equivalently the matrix of the map is written using an orthonormal trace basis. This fixes the normalization on both sides, including the scale of the shock displacement and the flux rows.

\begin{theorem}[Sharp normalized strong-shock margin]\label{thm:main}
For all sufficiently large $\Gamma_0$ on the stated physical branch, the allowable downstream stable trace space extends continuously on the closed frequency hemisphere, and the normalized five-dimensional boundary map is invertible at every point of that hemisphere. For the minimum singular value (not its square) in \eqref{eq:margin},
\begin{equation}
 \boxed{\displaystyle
 \lim_{\Gamma_0\to\infty}\Gamma_0^2 m(\Gamma_0)=\frac{3}{208\sqrt{111}}.}
 \label{eq:result}
\end{equation}
In particular, $m(\Gamma_0)\asymp\Gamma_0^{-2}$ with fixed positive comparison constants. Every sequence realizing the minimum to leading order approaches downstream acoustic glancing, modulo tangential rotation and frequency conjugacy. The theorem does not assert that the exact finite-strength minimizer is glancing for every $\Gamma_0$.
\end{theorem}
The coefficient in \eqref{eq:result} concerns precisely the chosen physical state coordinates and row scales, not an invariant numerical constant of shock stability independent of norms. The proof computes this coefficient via a rank-one boundary inverse and independently checks it in an orthonormal basis by minors.

\section{Exact downstream branch}
Stationarity and the Rankine--Hugoniot equations give the conserved baryon and energy fluxes $j_0,J_0$ and pressure jump:
\begin{equation}
 j_0=nGv=n_0V/\varepsilon,\qquad
 J_0=wG^2v=w_0V/\varepsilon^2,\qquad p-p_0=J_0(V-v).
 \label{eq:flux}
\end{equation}
Thus $G(w/n)=h_0/\varepsilon$. Introduce
\[
 d=\frac nw=\frac{\varepsilon G}{h_0},\qquad A_0=\frac{p_0}{w_0}=\frac1{104},\qquad
 c^2=\frac{4p}{3w}=\frac{1-d}{3},\qquad q=1-\frac vV .
\]
Here $c$ denotes the downstream sound speed. The EOS gives $p/w=(1-d)/4$, whereas \eqref{eq:flux} gives $p/w=G^2v(V-v)+A_0\varepsilon^2G^2v/V$. Hence the exact unsquared branch equation is
\begin{equation}
 (1-d)(1-v^2)-4v(V-v)-4A_0\varepsilon^2v/V=0.
 \label{eq:RHbranch}
\end{equation}
At $\varepsilon=0$ its polynomial is $(1-v)(1-3v)$. For a subsonic downstream state $0<v<c\le 1/\sqrt3$, the Lorentz factor is uniformly bounded; hence $d\to0$, and any such branch has limiting speed $1/3$ rather than $1$. The derivative in $v$ at $(1/3,0)$ is $-2$, giving a unique real smooth branch there by the implicit function theorem. Reconstructing $n,w,p$ from \eqref{eq:flux} and the EOS yields $n\asymp\varepsilon^{-1}$, $w,p\asymp\varepsilon^{-2}$, with positive pressure and compressive jumps for small $\varepsilon$. The entropy proxy $p/n^{4/3}$ grows as $\varepsilon^{-2/3}$ from its finite upstream value, so the entropy jump is admissible. The upstream speed $V$ is larger than $c_0=1/\sqrt{78}$ for small $\varepsilon$, and $v<c$ for the reconstructed downstream branch. This is the compressive Lax shock. In particular,
\begin{equation}
 (v,G,d,c^2,V)\longrightarrow(1/3,3/(2\sqrt2),0,1/3,1).
 \label{eq:branchlimit}
\end{equation}
Note that $d=O(\varepsilon)$ rather than $O(\varepsilon^2)$, so discarding rest-mass corrections before imposing the exact flux conservation is not a legitimate derivation of the quadratic stability loss.

\section{The complete stable trace space}
The fluid rest-frame derivative symbols for a mode $e^{\tau t+\lambda x_1+i\eta x_2}$ in the shock frame are
\[
 A=G(\tau+v\lambda),\qquad C=G(v\tau+\lambda).
\]
From \eqref{eq:model}, linearized baryon conservation, energy conservation and spatial momentum conservation in the rest frame give, after elimination of the energy variable,
\begin{equation}
 \begin{aligned}
 AR+CU+i\eta W&=0,\\ AP+c^2(CU+i\eta W)&=0,\\ AU+CP&=0,\\ AW+i\eta P&=0,\\ AZ&=0.
 \end{aligned}
 \label{eq:bulk}
\end{equation}
Indeed, $\delta e=nR+3wP$, so the rest-frame energy equation divided by $w$ is $A(dR+3P)+CU+i\eta W=0$. Subtracting $d$ times the first row gives the pressure equation. The entropy variable $R-P/c^2$ is transported by $A$, and $Z$ is transported separately. The pressure--velocity block, upon division of its pressure row by $c^2$, has a real symmetric positive definite coefficient of $\tau$: its $(P,U)$ block is $G\left(\begin{smallmatrix}c^{-2}&v\\v&1\end{smallmatrix}\right)$ and the remaining velocity coefficient is $G$. At $\lambda=i\kappa$ with $\kappa,\eta$ real the spatial symbols are skew-Hermitian. Taking the real inner product excludes an imaginary spatial root for $\Rea\tau>0$. The same argument applies to the entropy row and the upstream state.

At $\eta=0$ and $\tau>0$, the shock-frame characteristic speeds are $v$ (multiplicity three) and $(v\pm c)/(1\pm vc)$, which are nonzero at the physical states. Upstream all five speeds are positive, so no modes decay on $x_1<0$. Downstream four speeds are positive and one is negative; there are four stable and one unstable spatial eigenvalues, counted with algebraic multiplicity. The noncharacteristic normal matrices are invertible, and connectedness and the no-crossing result imply the same counts for the entire open right-half frequency domain.

Define the downstream acoustic cutoff and its physical square root by
\[
 \omega_*^2=\frac{c^2-v^2}{1-v^2}>0,\qquad S=\sqrt{\tau^2+\omega_*^2\eta^2}.
\]
For real positive $\tau$ choose $S>0$, and for $\Rea\tau>0$ continue analytically with $\Rea S>0$; the radicand avoids the nonpositive real axis there. On $\Rea\tau=0$ use the one-sided limit, so that beyond glancing the purely imaginary $S$ has imaginary sign matching that of $\tau$. The unsquared acoustic roots of $A^2=c^2(C^2-\eta^2)$ are
\begin{equation}
 \lambda_{s,u}=\frac{v(1-c^2)\tau\mp c(1-v^2)S}{c^2-v^2}.
 \label{eq:acoustic}
\end{equation}
At $\eta=0$, $S=\tau$ and the two roots are respectively $-\tau(1+vc)/(v+c)$ and $+\tau(1-vc)/(c-v)$. By no crossing, the minus/plus branches are stable/unstable throughout $\Rea\tau>0$; the convected modes have $\lambda_v=-\tau/v$. These formulas alone should not be used to normalize a basis by dividing through the stable acoustic detuning $A$, which vanishes at its coalescence with the convected root.

Instead, in the $(P,U,W)$ block the true spatial generator is $M=-C_1^{-1}C_0$, where
\[
 C_1=G\begin{pmatrix}v&c^2&0\\1&v&0\\0&0&v\end{pmatrix},\qquad
 C_0=\begin{pmatrix}G\tau&c^2Gv\tau&c^2i\eta\\Gv\tau&G\tau&0\\i\eta&0&G\tau\end{pmatrix}.
\]
There is an exact \emph{unstable left eigenrow}, $L=(S/c,-\tau,iGv\eta)$. Direct matrix multiplication yields
\begin{align*}
 L M-\lambda_u L=\biggl(&\frac{(1-v^2)(S^2-\tau^2)-(c^2-v^2)\eta^2}{(v-c)(c+v)},\;0,\\[-1mm]
 &\frac{-ic\eta(Sv+c\tau)(G^2v^2-G^2+1)}{G(v-c)(c+v)}\biggr)=0.
\end{align*}
Both cancellations use the defining square root and Lorentz identities. Extending by zero on the entropy and $Z$ coordinates gives, in the original trace variables, the row
\begin{equation}
 \boxed{\ell(x)=-\tau U+iGv\eta W+(S/c)P.}
 \label{eq:ell}
\end{equation}
For a generalized stable vector with $(M-\lambda I)^j x=0$, left multiplication by the unstable row gives $(\lambda_u-\lambda)^j Lx=0$. Since stable and unstable eigenvalues are distinct, the row annihilates every generalized stable trace, including the acoustic--vorticity coalescence. The two separate convected components are also annihilated. The row has squared norm at least $|\tau|^2+G^2v^2\eta^2$, uniformly separated from zero by \eqref{eq:branchlimit} and frequency normalization. Hence the kernel of \eqref{eq:ell} is precisely the four-dimensional stable trace space. No fictitious loss of a mode occurs at the coalescence.

The orthogonal projector $I-\ell^*\ell/\|\ell\|^2$ is continuous on the closed hemisphere, including acoustic glancing $S=0$, even though derivatives of $S$ may fail there. Normal incidence $\eta=0$ gives $U=P/c$; at $\tau=0$ the condition is $iGv\eta W+\omega_*\eta P/c=0$. This completes the stable trace analysis for every frequency, including all polarizations by tangential rotation.

\section{The physical boundary map and its inverse}
The graph $x_1=\psi(t,x_2,x_3)$ has normal covector $(-\psi_t,1,-\psi_{x_2},-\psi_{x_3})$. Linearizing the flux jumps and dividing by the prescribed $n$ and $w$ gives the normalized residual $y=Dx-j\psi$, restricted to $\ell(x)=0$. Since $\delta w/w=dR+4P$, differentiation of the normal fluxes $N^1,T^{10},T^{11},T^{12},T^{13}$ in \eqref{eq:trace} gives
\begin{equation}
 D=\begin{pmatrix}
 Gv&0&G&0&0\\
 G^2vd&4G^2v&G^2(1+v^2)&0&0\\
 G^2v^2d&4G^2v^2+1&2G^2v&0&0\\
 0&0&0&Gv&0\\0&0&0&0&Gv
 \end{pmatrix},\qquad
 j=\begin{pmatrix}\tau Gq\\\tau G^2q(1-vV)\\0\\i\eta k\\0\end{pmatrix},
 \quad k=G^2v(V-v).
 \label{eq:boundary}
\end{equation}
For the graph column, the jumps of laboratory baryon density and temporal energy are $[N^0]/n=Gq$ and $[T^{00}]/w=G^2q(1-vV)$, by \eqref{eq:flux}. The jump $[T^{10}]$ vanishes and the transverse stress jump is $[p]/w=k$. All relevant remaining jumps vanish. Thus \eqref{eq:boundary} contains every conservation row of the physical system, including the two transverse momentum equations and baryon conservation.

The limit matrix is
\[
 D_* = \begin{pmatrix}
 1/(2\sqrt2)&0&3/(2\sqrt2)&0&0\\
 0&3/2&5/4&0&0\\0&3/2&3/4&0&0\\
 0&0&0&1/(2\sqrt2)&0\\0&0&0&0&1/(2\sqrt2)
 \end{pmatrix},\qquad \det D_*=-3\sqrt2/128.
\]
In particular $D,D^{-1}$ are uniformly bounded along the strong branch. Write
\[
 X=D^{-1}j=(r\tau,p_*\tau,u\tau,i\eta G(V-v),0)^T.
\]
The coupled equations for its first three coefficients, obtained from the first three rows of \eqref{eq:boundary}, are
\begin{align*}
 vr+u&=q,\\
 4vp_*+(1+v^2-d)u&=q(1-vV-d),\\
 (1+3v^2)p_*+v(2-d)u&=-dvq.
\end{align*}
Subtracting the last equation from $v$ times the second and eliminating gives
\begin{equation}
 u=\frac{q[(1+3v^2)G^2(1-vV)-d]}{1-d-3v^2},\qquad
 p_*=-G^2qv(1-vV)-vu,\qquad r=(q-u)/v.
 \label{eq:X}
\end{equation}
The denominator $3(c^2-v^2)$ stays positive. By \eqref{eq:branchlimit}, $(r,p_*,u,k,\omega_*^2)\to(-1,-1/2,1,1/4,1/4)$. The scalar obstruction from the exact stable hyperplane is
\begin{equation}
 f=-\ell(X)=u\tau^2+b\tau S+k\eta^2,\qquad b=-p_*/c\longrightarrow\sqrt3/2.
 \label{eq:scalar}
\end{equation}
Here $u$ in \eqref{eq:X}--\eqref{eq:scalar} is a scalar elimination coefficient, not the four-velocity of \eqref{eq:model}. These three coefficients are positive for all sufficiently strong shocks. Importantly, $f$ is not a singular value; a uniform physical inverse is needed to identify the boundary margin.

If $f\ne0$, solve $y=Dx-j\psi$ and $\ell(x)=0$ exactly:
\begin{equation}
 \binom{x}{\psi}=\binom{D^{-1}}0 y+\binom X1\frac{\ell D^{-1}y}{f}.
 \label{eq:inverse}
\end{equation}
The right side takes values in the stable trace space with its inherited norm, plus the graph coordinate. Taking the operator norm and using the exact norm of a rank-one matrix yields
\begin{equation}
 \left|\frac1{\sigmin B_\varepsilon}-\frac{\mathcal N}{|f|}\right|
 \le\|D^{-1}\|,\qquad \mathcal N=\sqrt{1+\|X\|^2}\,\|\ell D^{-1}\|.
 \label{eq:norm}
\end{equation}
The domain is five-dimensional and the inverse into its ambient Euclidean coordinates has precisely the required operator norm. The prefactor $\mathcal N$ is uniformly bounded above and away from zero since $\|\ell D^{-1}\|\ge\|\ell\|/\|D\|$. Conversely if $f=0$, $(X,1)$ belongs to the stable-trace-plus-displacement domain and is in the kernel. This exact reduction connects the physical boundary conditioning to one scalar obstruction without arbitrary choices of eigenvector scales.

\section{Positive glancing slack and global frequency lower bound}
Substitution of \eqref{eq:X} into \eqref{eq:scalar} gives the identity
\begin{align}
 \delta:=u\omega_*^2-k
 &=\frac{(V-v)[1+3v^2-4Vv-d(1-v^2)]}{3V(1-v^2)^2}\
 &=\frac{4A_0\varepsilon^2v(V-v)}{3V^2(1-v^2)^2}>0.
 \label{eq:slack}
\end{align}
The second equality is exactly the unsquared RH relation \eqref{eq:RHbranch}, so the first-order rest-mass corrections cancel on the physical branch. Consequently
\begin{equation}
 \frac{\delta}{\varepsilon^2}\longrightarrow \frac{3A_0}8=\frac3{832}.
 \label{eq:deltalim}
\end{equation}
In particular $p_0>0$ is essential for this positive leading slack. At exact normalized acoustic glancing
\[
 \tau=\frac{\pm i\omega_*}{\sqrt{1+\omega_*^2}},\qquad
 \eta=\frac1{\sqrt{1+\omega_*^2}},\qquad S=0,
\]
we have $|f|=\delta/(1+\omega_*^2)$. Together with \eqref{eq:norm} this gives an upper bound $m(\Gamma_0)\le C\varepsilon^2$ for all small $\varepsilon>0$.

For the global lower bound on the entire frequency hemisphere, when $\tau\ne0$ put $z=S/\tau$. The real parts of $S,\tau$ are nonnegative, and their imaginary parts have the same sign (or at least one is zero) on the physical branch and its boundary limit. Thus $\Rea z\ge0$. Without squaring any equation for the zeros of $f$, use $z^2=1+\omega_*^2\eta^2/\tau^2$ to obtain
\begin{equation}
 \frac{f}{\tau^2}=a z^2+bz+c_\delta,
 \qquad a=k/\omega_*^2,\qquad c_\delta=\delta/\omega_*^2.
 \label{eq:factor}
\end{equation}
Here $a\to1$, $b\to\sqrt3/2$, and $c_\delta\asymp\varepsilon^2$ is positive, so $b^2-4ac_\delta>0$ for small $\varepsilon$. The polynomial is $a(z+r_1)(z+r_2)$ with $r_1,r_2>0$, $r_1\asymp\varepsilon^2$, $r_2\asymp1$. Since for $\Rea z\ge0$ and $r>0$ one has $|z+r|\ge r$ and $|z+r|\ge |z|$, we obtain both estimates
\begin{equation}
 |a(z+r_1)(z+r_2)|\ge c_\delta,\qquad
 |a(z+r_1)(z+r_2)|\ge C_1\varepsilon^2(1+|z|^2).
 \label{eq:posbounds}
\end{equation}
For the second, use the constant product when $|z|\le1$ and the product of the $|z|$ factors otherwise. In the latter case $|z|^2$ itself controls $\varepsilon^2(1+|z|^2)$ uniformly, since we restrict to small $\varepsilon$. Therefore
\[
 |f|\ge C_1\varepsilon^2(|\tau|^2+|S|^2)\ge C_2\varepsilon^2
\]
by $\omega_*^2\eta^2=|S^2-\tau^2|\le|S|^2+|\tau|^2$ and unit frequency norm. At $\tau=0$, $f=k>0$ directly; at normal incidence $f=(u+b)\tau^2$ is bounded away from zero. Combining with \eqref{eq:norm} proves global invertibility and $m(\Gamma_0)\asymp\varepsilon^2$, including at glancing and interior mode coalescence. No nonphysical square-root sheet was introduced.

\section{Asymptotic minimization and the leading coefficient}
Evaluating the normalized map at exact glancing gives one upper bound but does not by itself determine the best asymptotic constant over all complex frequencies. On the compact normalized closed hemisphere all of $f,X,\ell,D$ converge uniformly to the limiting expressions, because the physical square root is continuous there in the frequency variables and the positive parameter $\omega_*^2$. At $\varepsilon=0$, \eqref{eq:factor} reduces to $z(z+\sqrt3/2)$, so only $z=0$ can be a physical zero ($\Rea z\ge0$); the point $\tau=0$ is nonzero. Thus the only possible limiting zeros are the glancing points $\tau_*=\pm i/\sqrt5$, $\eta_*=2/\sqrt5$. By compactness and the continuous nonvanishing row \eqref{eq:ell}, the infimum in \eqref{eq:margin} is attained for small positive $\varepsilon$. Every minimizing frequency sequence satisfies $\sigmin B_\varepsilon=O(\varepsilon^2)$ by the glancing upper bound. Equation \eqref{eq:norm} then implies $|f|=O(\varepsilon^2)$, so all accumulation points must be these limiting glancing points.

The first bound in \eqref{eq:posbounds} yields on any such sequence, including arbitrary complex approaches to glancing,
\[
 \frac{|f|}{\delta}\ge\frac{|\tau|^2}{\omega_*^2},\qquad
 \liminf_{\varepsilon\downarrow0}\frac{|f|}{\delta}\ge\frac1{1+1/4}=\frac45.
\]
Exact glancing attains this last limit. The positive norm prefactor $\mathcal N$ has the same limiting value at both signs of glancing by complex conjugation combined with tangential reflection. At positive limiting glancing,
\[
 X_*=(-\tau_*,-\tau_*/2,\tau_*,i\eta_*/\sqrt2,0)^T,\qquad
 \ell_*=(0,0,-i/\sqrt5,i/\sqrt{10},0),
\]
whence
\[
 \|X_*\|^2=17/20,\qquad
 \ell_*D_*^{-1}=(0,-2i/\sqrt5,2i/\sqrt5,2i/\sqrt5,0),\qquad
 \|\ell_*D_*^{-1}\|^2=12/5.
\]
This gives $\mathcal N_*^2=111/25$. As $|f|=O(\varepsilon^2)$, the bounded additive term in \eqref{eq:norm} is negligible relative to $1/|f|$. Therefore $\sigmin B_\varepsilon/|f|\to5/\sqrt{111}$ along any minimizing sequence and along the exact glancing sequence. With \eqref{eq:deltalim}, the lower and upper limiting bounds agree:
\[
 \lim_{\varepsilon\downarrow0}\frac{m(\varepsilon^{-1})}{\varepsilon^2}
 =\frac3{832}\cdot\frac45\cdot\frac5{\sqrt{111}}=\frac3{208\sqrt{111}}.
\]
This proves Theorem~\ref{thm:main}.

\paragraph{Independent normalization check.}
At positive limiting glancing choose the orthonormal stable basis $E=[e_R,e_P,(e_U+\sqrt2e_W)/\sqrt3,e_Z]$ in the trace coordinates. In this basis the limiting boundary matrix is $H_*=[D_*E,-D_*X_*]$, of rank four. Cauchy--Binet identifies the squared product of the four nonzero singular values with the sum of squared $4\times4$ minors. Explicit exact evaluation gives
\[
 \sum_{|I|=|J|=4}|\det H_*[I,J]|^2=\frac{333}{20480},\qquad \|\ell_*\|^2=\frac3{10}.
\]
For direct verification of the minor identity, write $H_*=[D_*E,-D_*E\zeta]$ with $\zeta=E^*X_*$, so the sum is
$\det(E^*D_*^* D_*E)(1+\|\zeta\|^2)$ by Cauchy--Binet and the rank-one determinant formula. Indeed $\det(E^*D_*^*D_*E)=9/1024$ and $1+\|\zeta\|^2=37/20$, giving the stated fraction. At each small positive $\varepsilon$ and exact glancing, the analogous orthonormal basis $E_\varepsilon$ has velocity column proportional to $Gv e_U+\omega_* e_W$. The absolute determinant is
\[
 |\det[DE_\varepsilon,-DX]|=|\det D|\,\frac{|\ell(X)|}{\|\ell\|}
\]
since the last factor measures the normal component of $X$ to the stable space. The other four singular values converge to the nonzero limiting ones. This independently gives the coefficient
\[
 \frac{|\det D_*|(4/5)(3/832)}{\sqrt{3/10}\sqrt{333/20480}}
 =\frac{3}{208\sqrt{111}},
\]
in the specified physical norms. This orthonormal determinant/minor check is not a replacement for the global minimum argument; it checks the normalization-sensitive coefficient at the frequency that realizes the leading limit.

\section{Relation to established relativistic shock stability}
Kontorovich \cite{Kontorovich}, Sections 1--3, distinguishes conserved particle number from a chemically equilibrated ultra-relativistic fluid. His Eq.~(5.1) corresponds to the rest-frame sound cone in \eqref{eq:bulk}, with outgoing acoustic condition (7.4)--(7.6). For the pure radiation EOS the upstream and downstream speeds have product $1/3$, and spontaneous sound emission would require a superluminal upstream speed. Our finite-strength family retains positive rest density, the baryon RH row and the EOS rest-mass term; it is not the pure radiation system.

Freist\"uhler and Raoofi \cite{FR} describe the Lopatinski determinant and already establish qualitative stability for gamma-law gases in the range including $\gamma=4/3$ (Result~2.5). Their Eq.~(2.8) gives the same five conservation rows in different coordinates and order. In their notation $\rho=e$, $p_\rho=1/3$, $p_n=-1/3$, and $Q=p_\rho+np_n/(\rho+p)=c^2$ for the present EOS; replacing their spatial symbol $\beta$ by $-\lambda$ gives the acoustic dispersion in Eq.~(2.11). More explicitly, the slack in the established condition (2.13), divided by downstream $w$, is exactly
\begin{align*}
 &\frac{(p_\rho+v^2)[T^{00}]+np_n(1-v/V)-[p](1-v^2)}{w}\\
 &\quad=(1/3+v^2)G^2q(1-vV)-dq/3-k(1-v^2)\\
 &\quad=u(c^2-v^2)-k(1-v^2)=(1-v^2)\delta.
\end{align*}
This agrees with \eqref{eq:slack} and the glancing threshold of their Eq.~(2.27). We do not infer uniform stability at equality, where the limiting boundary map degenerates. Qualitative stability is established prior work; our result converts the exact slack to the normalized minimum singular value, including the matched constant over all frequencies.

The proof is specific to $\gamma=4/3,n_0=1,p_0=1/100$, the special-relativistic planar shock and the stated norms. It does not determine zero or shrinking upstream pressure, other EOS, finite domains, nonlinear evolution, gravity, or astrophysical predictions. The accompanying exact algebraic diagnostics check elimination, eigenrow and glancing matrix identities, not the continuum proof itself.

\section*{Use of AI}
This work was developed under the author's direction with extensive assistance from generative AI (ChatGPT) in mathematical research, verification and manuscript preparation. The AI assistant contributed to mathematical arguments and drafted most of the manuscript. The companion verification scripts are retained with the reproducible source.

\end{document}